\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\allowdisplaybreaks[2]
\title{Sharp spatial discrepancy and bounded exchange components for Spectre tilings}
\author{}
\date{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\maketitle
\begin{abstract}
For any two full-plane tilings by the strictly chiral Spectre with the
same allowed handedness, count the noncommon tiles around a discrepancy
and let \(L\) be the supremal radius of a discrepancy-free disk. We
prove the uniform two-scale count \(R^\sigma(1+R/L)^{2-\sigma}\), where
\(\sigma=\log(5+2\sqrt6)/\log(4+\sqrt{15})\), and construct distinct
pairs with \(L=\infty\). The discrepancy law is sharp for sparse
erasures. We also give a uniform bound on the number of exchange
components and show that at most one positive-density component can have
an arbitrarily large empty disk.
\end{abstract}
\section{Setting and a rigidity
input}\label{setting-and-a-rigidity-input}

We use one handedness of the strictly chiral geometric tile of
Smith--Myers--Kaplan--Goodman-Strauss {[}S{]}, not a polygonal version
with unrestricted reflection. All comparisons are in fixed positions.
The all-tiling hierarchy, including singular tilings, is the
tiling-by-tiling local derivation and composition of {[}S, Theorems 2.2,
4.1 and 5.1{]}. We use the corrected BGMS diagrams, and the similarity,
translation conjugacy and regular model-set description of {[}BGMS,
Theorems 4 and 9 and Corollary 11{]}. The already established
finite-modification rigidity [R] for the geometric Spectre is only an input
here. In particular, around a discrepancy the count in a disk of radius
\(R\) is at least \(cR\) for all large \(R\), uniformly. Indeed an empty
annulus of width greater than twice the maximal tile diameter would
allow one to splice across its middle circle, keeping a nonempty bounded
difference. Pack disjoint annuli of that fixed width around the
discrepancy.

We count tiles by a fixed equivariant puncture convention, with their
oriented types retained. Finite offsets between such conventions do not
affect the estimates. The two-step boundary calculation of Section 3
says that the interior-side and exterior-side child words along each of
the six superedges are determined by its signed type. Once the
appropriate boundary is aligned, each exterior boundary tile's label and
placement follow from the endpoint and successive child edge vectors.
Exactly three tiles meet at a marked vertex {[}S, Theorem 5.1{]}, so no
exterior tile meeting only at a vertex is missed by the edge words. Thus
two steps determine the full first exterior corona, for every legal
environment. This check concerns the individual marked hexagons, before
clustering the five model-set tile types. Since every actual tiling has
unique predecessors by {[}S{]} and the local coding, a large exact
agreement desubstitutes: one inverse step replaces a radius \(r\) by at
least \(r/\mu-C\) for a uniform \(C\) in the self-similar
representative, and iteration gives a common tile whenever the original
radius exceeds \(C'\mu^n\) for \(n\) steps. Conversely the forced corona
of a common tile scales to a neighborhood of that common supertile whose
width grows with the number of steps.

\section{A uniform law for individual Spectre
pairs}\label{a-uniform-law-for-individual-spectre-pairs}

Let \(\mathcal E(X,Y)\) consist of the punctures of noncommon tiles,
counted with multiplicities, and let \(M(x,R)\) be their number in a
closed ball. Define \[
L=\max\{1,\sup\{r:\text{some open ball of radius }r
\text{ misses }\mathcal E(X,Y)\}\}.
\] Both tilings are in fixed positions. Replacing the puncture
convention by exact tile agreement changes large hole radii by a bounded
amount.

\textbf{Theorem 1.} Put \(\lambda=4+\sqrt{15}\), \(\mu=\sqrt\lambda\),
\(\rho=\sqrt3+\sqrt2\) and \[
\sigma=\frac{\log\rho}{\log\mu}
=\frac{\log(5+2\sqrt6)}{\log(4+\sqrt{15})}
=1.110977264\ldots .
\] For any distinct full geometric Spectre tilings and any
\(x\in\mathcal E(X,Y)\), uniformly for \(R\ge1\), \[
M(x,R)\asymp R^\sigma(1+R/L)^{2-\sigma}. \tag{1}
\] Take \(R/\infty=0\). Constants depend only on the fixed geometry.
Thus every distinct zero-density pair exhibits the same power at every
centre on its discrepancy set. No strip of bounded width supports a
difference. We do not assume the difference to be one particular Conway
worm.

\textbf{Change of representative.} First we record a property of
translation conjugacies of repetitive FLC hulls with Meyer punctures.
Normalize axes and scales. A sufficiently large exact match in two
inputs forces a match on a prescribed fixed ball in their images up to a
translation of size at most \(\tau\), as small as desired by uniform
continuity. The correction vector is the same for all such matches of
this pair, even in disconnected regions. Indeed subtract the equations
for corresponding punctures in two matches. The difference of the two
corrections is the difference of two return vectors in the output
language. The return vectors belong to a common uniformly discrete
difference set by repetitivity and Meyer. Choose \(2\tau\) below its
separation.

For precision, first fix a small tolerance for the inverse conjugacy and
its required match radius. Take the forward output radius larger than
that, with forward tolerance so small that the inverse image of its
correction also has size below the inverse tolerance. After applying one
forward correction to the second image, the inverse correction at the
original large match is exactly the opposite shift, since the inputs
agreed there. It is unique by puncture separation, and is the same at
all other large matches of the adjusted outputs. It follows that the two
discrepancy sets, for the original pair and the adjusted images, are
within bounded Hausdorff distance. This applies in both directions. A
distinct pair with a large match cannot become identical, since a
sufficiently small nonzero translation cannot preserve even one matched
puncture of a given colour.

For example, if a point is far from the input discrepancy set, the
corresponding large input match supplies a corrected match at that
point, which keeps it away from the output discrepancy set. Apply the
inverse implication for the opposite inclusion. The change transfers
count bounds since each ball of fixed radius has bounded multiplicity
and comparison radii can be enlarged or shrunk by a constant. Large hole
suprema differ by at most a constant. In particular it transfers the
linear lower bound from Section 1 without requiring the representative
to admit free geometric splicing.

Apply this argument to the Spectre and the nine oriented CASPr hexagons
of {[}BGMS, §§3--6{]}, related by local codings, change of shape and
conjugacy up to similarity. These point systems are Meyer by the
published description and local derivation (finitely many puncture
offsets suffice). In what follows, a marked point of the hexagon system
is the vertex average specified below, with the entire oriented hexagon
recorded as its colour. Use the arithmetic mean of the six vertices and
multiply all positions by six in CASPr. If two original tilings do not
share a sufficiently large patch at the same place, their discrepancy
count is already comparable to area. A common tile restricts relative
frames to finitely many possibilities. In such a frame the marked
primitive description gives finitely many compact translational
components. Distinct components cannot share arbitrarily large patches,
by compactness. Hence for the remaining pairs we can work in one
translational hull.

\textbf{Pairs with a common descendant.} Write \(\xi=e^{\pi i/3}\) and
\(\mathcal O=\mathbb Z[\xi,\lambda]\). The one-step map on physical
coordinates is \[
S(z)=\frac{-\lambda+(1+\lambda)\xi}{3}\overline z,\qquad S^2(z)=\lambda z.
\] Use the internal conjugation sending \(\lambda\) to \(8-\lambda\) and
fixing \(\xi\) (extra complex conjugation leaves norms unchanged). The
scale factors are \(\mu\) and \(\mu^{-1}\). The displacements \(d\) of
child punctures relative to the expanded parent satisfy \(|d|\le144\),
\(|d^\star|\le12\). The integer verification is detailed in Section 3.

Call a pair of points, one from each layer, \emph{live} if they are not
the same marked point but some pair of their descendants is the same
marked point at a common positive depth. Every live pair has two missing
endpoints. Indeed all descendants of a common point are common, with
unique ancestry in each layer. The length of a live displacement is at
most \(288/(\mu-1)<162\), by pulling a coincidence back through the
digits.

When two configurations share one marked point somewhere, each missing
first-layer point has a live partner. Realize the two finite patches
containing that common point and the required neighbourhood of the
missing point in one repetitive tiling. Superposing their common points
gives a return. The local-list argument below ensures that some
descendant is matched. This also works with the layers exchanged.

\textbf{Why the local list yields a match.} The marked substitution has
54 oriented labels. Its square is recognizable and primitive, and its
translation hull has pure point spectrum {[}BGMS{]}. At an occurrence of
a same-type return \(u\), the corresponding common marked tile has
positive frequency in the superposed tiling \(T,T+u\). The two-step
boundary forcing established below provides a complete one-tile corona
around each common twice-substituted tile; after \(2n\) steps further
substitutions scale that common region. More precisely, the one-corona
patch covers a uniformly thick neighborhood of the closed supertile, by
compactness and the finite list of legal neighborhoods. Scaling this
neighborhood gives a uniformly positive fraction of space with agreement
on balls whose radii tend to infinity. This can also be seen using the
uniformly positive frequency of the original common tile in the
pre-substitution tiling and measuring the centers in scaled copies of a
fixed interior subregion. The original common tile frequency is fixed
for \(u\), not required to be uniform over returns.

Let \(f\) be a modulus-one eigenfunction of character \(\chi\).
Approximate it in \(L^2\) by a continuous function, use uniform
continuity on the agreement event, and apply the triangle inequality. If
this event has probability at least \(a>0\), the result is \[
 \sqrt a\,|1-\chi(S^{2n}u)|\le 2\|f-g\|_2+o(1).
\] Thus every character tends to one on \(S^{2n}u\), and pure point
spectrum gives strong convergence to the identity on \(L^2\). For a
small bump on each marked puncture comb, its squared \(L^2\) difference
along this translation is a fixed positive multiple of the density of
unmatched punctures of that color. In fact \(S^{2n}u\) is again a
same-color return (follow the same descendant choice at the two original
occurrences), so distinct combined centers have separation bounded below
uniformly by the Meyer property. Disjoint bump supports give the claim
by averaging. Consequently the unmatched density tends to zero for each
\(u\).

At a first-layer puncture record its label and the second-layer labels
and offsets within a fixed radius \(A\). Choose \(A\) so that
\(\mu^{-1}(A+2d_*)<A\), where \(d_*\) bounds the digits for the rule
being used (take the squared rule and replace \(\mu\) by \(\mu^2\) if
necessary). Child lists are determined by the parent list: any
child-offset of length at most \(A\) has its two parents at relative
distance at most \(\mu^{-1}(A+2d_*)\). Every actual list for a same-type
return has positive frequency by repetitivity, since it is certified by
a finite patch of the unshifted tiling. If a list had no match among its
descendants, its original occurrences would generate only missing
descendants at every depth. Unique ancestry and primitive descendant
counts would give an unmatched density bounded below by a positive
constant, a contradiction. A common marked point in an arbitrary pair
allows the two finite configurations defining a list to be realized in
one repetitive tiling around two occurrences of that common marked
point. Their superposition is a same-type return and has the same list.
Its matching descendant is therefore valid for the actual pair. This
proves the live-partner assertion without any typical-pair hypothesis.

Within one CASPr tiling each point difference belongs to \(\mathcal O\)
by edge addition and its internal norm is at most \(24/(1-\mu^{-1})\).
Indeed repeatedly take ancestors. Their physical distances stay bounded
for all sufficiently high levels by inverse contraction. Their possible
displacements therefore belong to a finite set by FLC, and the
contracted internal residual vanishes. In a pair with a common point,
subtract two such differences. Cross-layer differences belong to
\(\mathcal O\) and have internal norm at most \(48/(1-\mu^{-1})\). Six
forward steps from such a level bring all differences of descendants
into \(|v^\star|\le38\), since \[
\frac{24}{1-\mu^{-1}}+\mu^{-6}\frac{48}{1-\mu^{-1}}<38.
\] This internal bound is then forward invariant. Integrality for actual
cross-layer differences persists since descendants of a common point are
common.

Record a live pair by its two types, relative orientation, and
displacement after rotating the first type into standard orientation.
From the nine equality states enumerate backwards all noncoincident
predecessors in \(\mathcal O\) with internal norm at most 38, stopping
at equality. Edges count child choices. The graph is finite by
discreteness of the joint embedding and the physical bound. It can
contain unrealizable states. Crucially, at an actual occurrence every
outgoing edge is realized, since the two digit choices are independent
and a path to coincidence certifies liveness. No test of positive-area
intersection of fractal tiles is needed.

The supplied verifier obtains 10,951 noncoincident states. The diagonal
strongly connected components have the following characteristic
polynomials.

\[
\begin{array}{r@{\qquad}l}
\text{Number of blocks}&\text{Characteristic polynomial}\\
10{,}851&x\\
4&x-1\\
35&x^2-1\\
1&x^{18}(x^2-1)^2(x^4-10x^2+1)
\end{array}
\]

Paths of length \(n\) from any state thus number \(O(\rho^n)\). From a
state reaching the last component they number at least \(c\rho^n\) for
all sufficiently large \(n\), by staying in that component and using a
positive Perron vector, even if periodic. From all other states they
number at most a fixed polynomial in \(n\). These bounds include
multiplicities. From a particular actual pair different paths yield
distinct ordered descendant pairs by unique ancestry, since each step
restores the simultaneous rotation. The bounded partner radius bounds
the number with a given endpoint.

\textbf{Proof of Theorem 1.} Work first in the CASPr geometry, on pairs
admitting a shared sufficiently large patch. Let \(R\) be large but at
most a sufficiently small fixed multiple of \(L\). Desubstitute an even
number of steps \(n+6\) so that \(\mu^n\asymp R\) and the coarsest
layers have a shared marked point. This is possible by the inverse
recognition bound \(C\mu^{n+6}\) from local recognizability, using a
hole of radius greater than \(L/2\) when \(L\) is finite and large. Go
forward six steps. Then the internal bound holds and shared points
persist. In the remaining \(n\) steps every fine missing point over
\(B_R(x)\) has a live partner. Tracing the pair back \(n\) steps gives a
path in the graph. An ancestor of a live pair must itself be live, by
unique ancestry of any future coincidence. The initial pairs lie within
bounded distance of \(S^{-n}x\) by the digit series. There are boundedly
many of them. This gives \(M(x,R)\le CR^\sigma\).

If none of these initial pairs could reach the last component, the
polynomial path bound would imply \(M(x,R)\le C(1+\log R)^a\) for a
fixed \(a\). This contradicts the uniform linear lower bound from
finite-modification rigidity for all sufficiently large \(R\). One pair
must therefore reach that component. Its descendant paths give at least
\(c\rho^n\) distinct missing points up to bounded multiplicity, all in
\(B_{C'R}(x)\) by the digit bound. Applying this argument starting at
\(R/C'\) gives the lower bound at \(R\). The constants are independent
of the pair, location and scale.

For finite large \(L\), the estimates extend to \(R\) comparable to
\(L\) by fixed-factor covering and monotonicity. Balls in an upper cover
meeting the discrepancy set can be recentred there and doubled. For
\(R\) much larger than \(L\), pack or cover with balls of scale \(L\).
Every ball of radius \(2L\) contains a discrepancy. Using a grid with
sufficiently large constant spacing times \(L\) gives disjoint subballs
centred at discrepancies for the lower bound. Both bounds have order
\((R/L)^2 L^\sigma\). Bounded \(L\) or \(R\) follow directly from
packing and the definition of \(L\). Transfer back by the
change-of-representatives argument. \(\square\)

\textbf{Sharpness.} Distinct pairs with \(L=\infty\) exist. Take nonzero
returns of increasingly large patches of a repetitive aperiodic tiling.
In each pair of translates, centre at a closest discrepancy to the
original patch centre. The radii of the now tangent empty balls tend to
infinity. Pass to a pointed subsequence with convergent radial
directions. The pair has exact local compactness because it shares a
tile and its interlayer offsets lie in a common locally finite
difference-of-differences set by Meyer. The central mismatch survives
and the limit has an empty open half-plane for the discrepancy set. This
proves sharpness without using pictures of singular worms.

An erasure set of \(o(R^\sigma)\) punctures in large balls about the
origin can never hide a difference. At order \(R^\sigma\) examples
exist. One may equivalently count occupied unit boxes up to constants.
This is an exact uniqueness statement for full-plane data, with no
decoding time bound.

\section{Exact finite-state
computation}\label{exact-finite-state-computation}

Run \textbf{check\_742c.py} with standard Python 3 and assertions
enabled. No external files, network or floating-point eigenvalue tests
are used. The hand-entered data are {[}BGMS, Eq. (3), Figs. 3 and 4 of
v3{]}, compared to {[}S, Figs. 4.1--4.2 and 5.1{]}. The journal
correction concerns Fig. 4. For clarity the vertices of a hexagon are
numbered clockwise from the top, starting at zero. Letters
G,D,T,L,X,P,S,F,Y denote
\(\Gamma,\Delta,\Theta,\Lambda,\Xi,\Pi,\Sigma,\Phi,\Psi\). Letters a
through h encode the edge labels
\(\alpha,\beta,\gamma,\delta,\epsilon,\zeta,\theta,\eta\). Each hexagon
carries six letters, starting at its top vertex. A clockwise edge
numbered \(j\) contributes \(\xi^{4-j}e\) for the corresponding
reference vector \(e\) in Eq. (3). Reversing an oriented arrow and the
sign together gives this convention. In physical coordinates positive
real points up.

Child slots, in order, are the central left and central right hexagons,
the upper left and upper right, the lower left, lower middle and lower
right, and (except for G) the bottom one. Their rotations in sixth-turns
are \(0,1,2,1,4,5,0,5\). For a parent turned by \(r\) subtract \(r\)
from all child turns and rotate all digits by \(-r\). The reflected top
vertex of the standard parent maps to vertex 4 of the lower-left slot
for D and S, and vertex 5 there otherwise. All six parent vertices after
applying \(S\) are checked on the rim, as are consistency of shared
edges, all signed edge matches inside each patch, primitivity and the
forced boundary words. A two-step word reverses the ordering within the
affected one-step edge, combining the two rotation differences with
opposite signs. Here is the child-type input.

\begin{center}\begin{tabular}{ll}
Parent & Child types \\
G & GSFXPDT \\
D & GSFPXDFX \\
T & GSFPYDFP \\
L & GSFPYDFX \\
X & GSFYYDFP \\
P & GSFYYDFX \\
S & GSLPXDFX \\
F & GSFPYDFY \\
Y & GSFYYDFY \\\end{tabular}\end{center}

For relative parent turn \(w\), two standard digit choices
\((u,r),(v,t)\) (turn, displacement) give a normalized child of relative
turn \(k=v-w-u\) and displacement \[
x=\xi^{-u}(Sh+\xi^{-w}t-r).
\] Thus the inverse traversal tries all parent choices for the two child
types, sets \(w=v-u-k\) modulo 6 and computes \[
h=(8-\lambda)S(\xi^u x+r-\xi^{-w}t).
\] No integral solution is lost by checking divisibility by 3 before the
last multiplication since \(8-\lambda\) is a unit. The reverse graph
includes all fine paths that matter by the forward invariance of the
internal bound. Each noncoincidence edge multiplicity is checked
independently in the forward direction. The script computes component
characteristic polynomials by integer traces and Newton identities. It
also checks a smaller forward graph from a single return and its
rotations. That calculation alone, with 289 live states, is insufficient
for Theorem 1. The reverse graph includes 10,960 states counting the
nine terminal equalities.

\section{Uniformly bounded exchange
components}\label{uniformly-bounded-exchange-components}

For two geometric tilings \(X,Y\) discard common tiles and make a
bipartite graph on the remaining tiles. An edge means intersection of
interiors across the layers. A component \(C\) has the same closed
support on its two sides. To see this, away from tile boundaries each
point covered by one side is also covered by the other side of that
component. Pass to closures using local finiteness and regular
closedness. Any subcollection of components can be switched
independently. Conversely, a full tiling using only tiles of \(X\cup Y\)
must keep every common tile and choose one side of each component.
Indeed on the open intersection of each crossing pair exactly one tile
must be taken, and the condition propagates along paths.

Write \(X_C\) for a single switch from \(X\). Define \(L_C=L(X,X_C)\) by
Section 2. Say a component is sparse when \(L_C=\infty\). By Theorem 1
this is equivalent to having zero upper density of its punctures.
Otherwise it has positive lower density.

\textbf{Theorem 2.} There are absolute constants \(J,H_0\) for the fixed
Spectre such that the graph of \emph{every} pair of full-plane tilings
has at most \(J\) components. At most one component has
\(H_0<L_C<\infty\). In particular, after agreement anywhere on one
sufficiently large disk, there is at most one component with positive
lower density. The number of full-plane tilings selectable from the two
given tile sets is a power of two bounded by \(2^J\).

The part concerning positive density uses a rigidity statement for
additive observations. We include its proof. The spectral inputs for a
single Spectre translation hull are unique ergodicity, pure point
spectrum with continuous eigenfunctions, a frequency group of rank at
most four contained in a finitely generated free abelian group, and
invariance under a sixth-turn. These follow from {[}BGMS, §§1, 4--6{]}.
For the rank assertion one can pass through the regular CASPr model set.
The physical translation on the quotient by the four-dimensional lattice
has dense image. Almost all torus parameters miss the window boundaries
by countability and null boundary. Coding those parameters by the
windows gives the invariant probability of the model set by unique
ergodicity. Thus its measurable eigenvalues belong to the image of the
dual lattice, isomorphic to a subgroup of \(\mathbb Z^4\). Local
equivalence and conjugacy up to similarity preserve these assertions. We
use the symmetry of the original hull, so individual tile observations
remain additive.

\textbf{Lemma (detection of two directions).} Choose punctures
equivariantly and write \(\Gamma\) for the group of frequencies of the
translation action on this hull. For \(k\in\Gamma\) let \(e_k\) be a
continuous eigenfunction of modulus one, normalized at a base tiling.
Write \(r=\mathrm{rank}(\Gamma)\). Using a basis identifies \(\Gamma\)
with \(\mathbb Z^r\) and its dual with \(\mathbb T^r\). There is a
finite set \(\mathcal F\subset\Gamma\) such that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  each \(k\in\mathcal F\) has nonzero Fourier coefficient for a
  continuous observable linear in one oriented puncture comb,
\item
  for any nonzero \(u,v\in\mathbb R^r\) some \(k\in\mathcal F\) has both
  \(k\cdot u\ne0\) and \(k\cdot v\ne0\).
\end{enumerate}

\emph{Proof.} Let \(\mathcal S\) comprise all frequencies with nonzero
coefficient in any of the observables \[
f_{i,g}(Z)=\sum_{z\in Z_i}g(z),\qquad g\in C_c(\mathbb R^2).
\] These continuous functions separate tilings. Their algebra is dense
by Stone--Weierstrass. The map \(\pi(Z)=(e_{k_1}(Z),\ldots,e_{k_r}(Z))\)
for a basis carries the invariant probability to Haar probability, since
the integral of every nonconstant character is zero. By pure point
spectrum the pullback is an isometry onto all of \(L^2\). In particular
\(\mathcal S\) generates \(\Gamma\). Indeed otherwise all these
observables and their products are measurable with respect to a proper
quotient of the torus, contradicting density. A sixth-turn acts on
frequencies by an integral linear map \(U\) with \(U^2-U+I=0\), and
preserves \(\mathcal S\). The equation holds on physical frequencies,
hence on their abstract free abelian group. The real rank is positive
and even, so it is two or four.

Suppose \(\mathcal S\) were contained in the union of two real
hyperplanes through zero. For each nonzero \(k\in\mathcal S\), the three
distinct lines spanned by \(k,Uk,U^2k\) lie in their real two-plane. Two
of these lines must lie in the same hyperplane. Thus the entire plane
belongs to one of the two hyperplanes. The largest \(U\)-invariant
subspace inside a hyperplane has even dimension at most \(r-2\), by the
quadratic equation. For \(r=2\) this is impossible. For \(r=4\) there
must be two complementary planes \(P,Q\) covering \(\mathcal S\), since
it spans. They are rational, being spanned by the indicated integral
orbit vectors.

The torus factors with character groups \(P\cap\Gamma\) and
\(Q\cap\Gamma\) are independent for Haar measure. This follows by
integrating products of characters since the two groups have zero
intersection. For a disk \(B\) about zero with radius less than half the
common puncture separation and small enough that each colour has
probability strictly between zero and one of occurring in it, the event
that \(B\) contains a colour \(i\) puncture has indicator \(I_i\) equal
to a linear count. Such indicators are \(L^2\) limits of the continuous
linear observables by approximation, since punctures on the circle have
probability zero. Their spectra lie in \(P\cup Q\). Thus \(I_i\) is a
sum of two independent real functions on the two factors, assigning the
constant to one factor. A binary random variable cannot be a sum of two
independent nonconstant real variables. Two distinct support points in
each summand would give at least three support points in the sum. Each
\(I_i\) therefore depends on a single factor. All the \(I_i\) have
positive probability and are mutually exclusive, so they must use the
same factor. This holds for a sequence of disks shrinking to zero,
always with the same factor by nesting. Their translates also depend on
that factor. Convolving with test functions and normalizing by disk area
now puts every \(f_{i,g}\) on the same factor, by uniform approximation
of the test functions with disk averages and uniform local point bounds.
This contradicts generation of \(\Gamma\).

It follows that for each pair of unit directions some frequency in
\(\mathcal S\) detects both. The corresponding open sets cover the
product of two unit spheres. A finite subcover proves the lemma.
\(\square\)

\textbf{Four switches.} For two components \(C,D\) consider the four
tilings \(X,X_C,X_D,X_{CD}\). If the union of the components misses a
sufficiently large disk, all four, translated together, are in one
translation hull and close in the local topology. Indeed after
normalizing a common tile there are only finitely many compact
translation hulls, as in Section 2. Disjoint ones have positive
distance. We choose constants uniformly over these finitely many
possibilities.

For any \(k\in\mathcal F\) take the linear observable supplied by the
lemma. Its values on the four tilings satisfy the additive identity at
every translate. Multiply that identity at translation \(t\) by the
conjugate of the dynamical character at \(t\) and average over large
balls. For each tiling \(Z\) the average converges to
\(e_k(Z)\int f_{i,g}\overline{e_k}\) by unique ergodicity applied to the
continuous product. The common scalar is nonzero. Thus \[
e_k(X)+e_k(X_{CD})=e_k(X_C)+e_k(X_D). \tag{2}
\] Four points on a sufficiently short arc of the unit circle satisfying
(2) have identical unordered pairs on the two sides. A nonzero midpoint
determines a unique unordered chord, including the degenerate case.
Hence for each \(k\) at least one of the two single switches leaves
\(e_k\) unchanged.

Take the disk large enough for this arc condition simultaneously and for
the two torus phase differences from \(X\) to have lifts \(u,v\) so
small that \(|k\cdot u|,|k\cdot v|<1\) for all \(k\in\mathcal F\), in
turns. the lemma then forces \(u=0\) or \(v=0\). Equal torus coordinates
of two tilings sharing a tile imply zero density of their exact marked
differences. Indeed approximate any \(f_{i,g}\) in \(L^2\) by finite
sums of continuous eigenfunctions. These sums agree along the two entire
orbits. Unique ergodicity applied separately to the squared
approximation errors makes the mean squared discrepancy of \(f_{i,g}\)
zero. Choose a sufficiently small nonzero bump for each colour.
Cross-layer offsets are uniformly separated from zero except at a
coincidence because of the common tile and Meyer, as in Section 2.
Taking the bumps with disjoint supports around distinct centres in the
combined point set gives zero upper density of all differences. Thus one
of the switches is sparse.

\textbf{Proof of Theorem 2.} We have shown that the union of any two
nonsparse components meets every disk of a fixed radius \(H\) in a
discrepancy puncture (enlarge by a tile diameter if needed). Such a
union has lower density at least \(c_H>0\) by packing. By (1), the upper
density of an individual nonsparse component is at most
\(C L_C^{\sigma-2}\), by taking large radii at one of its punctures.
Choose \(H_0\) with \(2C H_0^{\sigma-2}<c_H\). There can be at most one
nonsparse component with \(L_C>H_0\). Those with \(L_C\le H_0\) are
uniformly bounded in number since each meets the same ball of radius
\(2H_0\) and the density on a bounded ball is uniformly bounded.

Finally switch any finite nonempty collection of \(m\) sparse components
simultaneously. The union has zero upper density, so Theorem 1 gives an
upper bound \(C(2R)^\sigma\) about one of its points. For sufficiently
large \(R\) the radius-\(2R\) ball contains a radius-\(R\) ball centred
at a point of each selected component. Each of the \(m\) components
contributes at least \(cR^\sigma\) by its own instance of Theorem 1. The
balls may overlap but the counted tiles are disjoint. Hence
\(m\le 2^\sigma C/c\), independently of the collection. This proves G.
\(\square\)

In particular for a pair with \(L>H_0\) finite the nonsparse component
exists, is unique and satisfies \(L_C\asymp L\) by comparing densities
in (1). Deleting the other components leaves exactly the part
responsible for area growth at large scales. For \(L=\infty\) every
component separately has the fractal growth law of Theorem 1.

\section{References and
reproducibility}\label{references-and-reproducibility}

{[}S{]} D. Smith, J. S. Myers, C. S. Kaplan and C. Goodman-Strauss,
\href{https://escholarship.org/content/qt4xn41982/qt4xn41982.pdf}{A
chiral aperiodic monotile}, Combinatorial Theory 4 (2024), no. 13,
especially Theorems 2.2, 4.1, 5.1 and Figures 4.2 and 5.1.

{[}BGMS{]} M. Baake, F. Gähler, J. Mazáč and L. Sadun,
\href{https://arxiv.org/abs/2411.15503v3}{On the long-range order of the
Spectre tilings}, particularly Equation (3), Figures 3--4, Theorems 4
and 9 and Corollary 11. The publisher's
\href{https://doi.org/10.1007/s00454-026-00885-z}{correction} replaces
Figure 4. Their boundary-dimension computation gives the same number in
a different setting; it does not give the pairwise discrepancy law.

[R] requirebuzz, \href{https://requirebuzz.github.io/results/mrn-20270101-53-requirebuzz-hat-spectre/}{Hat and Spectre finite-modification rigidity}, \href{https://requirebuzz.github.io/mrn-20270101-53-requirebuzz-hat-spectre-v1.pdf}{first edition}. Only its Spectre assertion is used.

The supplied archive contains the original checked arithmetic and a
second implementation based on a separate transcription of the corrected
diagrams. The second implementation uses generic integer ring
multiplication, reconstructs the signed rim, checks the possible arcs
including exits to coincidence, and uses Tarjan components and exact
characteristic polynomials.

AI tools used: ChatGPT
\end{document}